\documentclass[11pt]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{Finite-Change Rigidity of Hat and Spectre Tilings}
\author{requirebuzz}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
Two whole-plane tilings by the Hat that differ on only finitely many tiles are equal, answering Conjecture 8 of Batle and Bednorz. The same conclusion holds for the strictly chiral Spectre. The proof uses border forcing to obtain recurrence even for patches on boundaries of arbitrary order, and an extremal argument to exclude changes in a finite region. It applies to singular tilings as well.
\end{abstract}

Tiles are recorded as positioned copies of the geometric prototile. Both mirror images are permitted for the Hat; for the Spectre one handedness is fixed and only its direct isometric copies are used.

\begin{theorem}
If two whole-plane Hat tilings agree outside a bounded set, they coincide. The same holds for whole-plane tilings by the strictly chiral Spectre. In either family a region that is a finite union of tiles of an actual whole-plane tiling has a unique filling by allowed tiles.
\end{theorem}

\begin{lemma}
In each of these two families, any finite patch of any whole-plane tiling occurs, up to an allowed rigid motion, within every sufficiently large disk of every whole-plane tiling. The radius depends on the patch but not on the tiling or disk centre.
\end{lemma}

\begin{proof}
For the Hat, Smith et al.~\cite[Theorems 4.1 and 5.1]{hat} obtain the hierarchy in every whole-plane tiling, with the two mirror classes exchanged by reflection. Baake, G\"ahler and Sadun~\cite[Lemma 7 and Fig.~2]{bgs} prove a forced belt of positive thickness for the overlapping pseudo-inflation; its thickness grows with the scale. The proof uses the matching rules, including the threefold vertex conditions. In particular a boundary patch is not being inferred merely from its membership in a disjoint supertile. At a sufficiently high order, a supertile whose footprint contains the centre of a disk covering the given patch determines all tiles meeting that disk: the forced belt covers the disk even when the centre is on the boundary. One may take this disk larger by a fixed margin to transfer from metatiles to individual Hats. Every parent produces an H metatile, and H produces all four types, as seen in the substitution diagrams. Thus the supertile type that determines the patch occurs in all supertiles a fixed number of orders higher, up to allowed rigid motion.

For the strictly chiral Spectre, Smith et al.~\cite[Theorems 2.2, 4.1 and 5.1]{spectre} obtain composition into the hierarchy of nine marked hexagons for every whole-plane tiling. The handedness is reversed at each step; take the even iterates. Baake et al.~\cite[Sections 3--4 and Figs.~3--4]{bgms} establish border forcing for these nine collared types, unlike the uncollared two-type system. The scaled self-similar realization and local decoding identify the corresponding finite patches in the geometric tilings. Growing forced neighbourhoods again place any fixed patch, including one meeting boundaries of arbitrary order, in the region determined by some finite-order supertile. The incidence rule is primitive up to rotations in the even iterates (each image contains the central type, and the iterates of that type contain all nine). Hence the forcing supertile occurs in all supertiles of some larger even order. Rotations in this argument preserve the allowed handedness.

For either shape, at the fixed larger order the supertiles and their determined patches are uniformly bounded in diameter. Taking a supertile whose footprint contains the centre of a disk proves the claimed uniform recurrence.
\end{proof}

\begin{proof}[Proof of the theorem]
Suppose two distinct patches \(P,Q\) fill the same finite union, with \(P\) part of a whole-plane tiling. Each allowed replacement leaves the exterior tiled, since the geometric unions are identical. In the original tiling, recurrence and the finite set of relative orientations give two disjoint occurrences of \(P\) in the same orientation and parity, so that they are translates of each other. Replace the second by \(Q\) in the corresponding frame. The resulting whole-plane tiling contains a finite patch \(W\) displaying both choices for translates of the same region.

Fix the exterior of a disk in this last tiling. Choose the disk large enough that every whole-plane tiling agreeing with that exterior contains an allowed congruent copy of \(W\) well inside the disk; apply the lemma at the centre. There are finitely many fillings for this fixed exterior: both tiling families have finite local complexity modulo rigid motions (from their metatile descriptions), and a common tile in the exterior fixes the frame up to finitely many symmetries. Order tiles by the lexicographic order of selected equivariant interior points, breaking ties by oriented type. Order the finitely many fillings according to the first tile in their symmetric difference, preferring the filling containing that tile. This comparison is invariant under simultaneous translation. Take a maximal filling. The two subregions displayed by its copy of \(W\) are translates of each other, even if the whole copy is rotated or reflected. In their common translated frame one of the two displayed fillings is worse. Replacing it with the better one increases the maximal filling, a contradiction. If two tilings differ only in a bounded set, their respective noncommon tiles have the same union and are finite, giving exactly such a replacement. This proves the theorem.
\end{proof}

The Hat conclusion answers Batle and Bednorz~\cite[Conjecture 8]{bb}; the Spectre conclusion is its geometric counterpart. No quantum-code conclusion or claim about fillings not extendable to the plane is made.

There is also a uniform linear lower bound on the number of differences near any differing tile. A collar of width exceeding twice the maximal tile diameter around a circle determines the interior: if two tilings agree in that collar, splicing across its middle circle gives a valid whole-plane finite replacement. Around a differing tile, every such collar whose inner circle encloses the tile therefore contains a discrepancy. Taking disjoint collars, with radii separated by more than their widths and a tile diameter, gives at least \(cR\) different tiles in a disk of radius \(R\) for all sufficiently large \(R\), with \(c>0\) depending only on the geometry.

\noindent AI assistance was used.
\end{document}